\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}

\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\Per}{Per}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\sgn}{\operatorname{sgn}}

\title[The initial spectrum of weighted products]{The full range of Cheeger asymptotics for nonlinear Dirichlet spectra of weighted products}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\subjclass[2020]{Primary 35P15; Secondary 35J92, 49Q20, 58J50}
\keywords{Dirichlet spectrum, Cartesian products, Cheeger inequality, Krasnoselskii genus, heat semigroup}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={The full range of Cheeger asymptotics for nonlinear Dirichlet spectra of weighted products}}
\begin{document}
\begin{abstract}
Consider products of independently dilated copies of finitely many connected weighted Lipschitz domains. Write $E$ for the sum of their first Dirichlet eigenvalues. The full Dirichlet Cheeger constant is asymptotic to $2\sqrt E$ if and only if the largest summand is $o(E)$. Under this condition the genus eigenvalues of every fixed $p$-Laplacian, $1<p<\infty$, satisfy $\lambda_{k,p}^{1/p}\sim 2\sqrt E/p$ for precisely the indices at which the linear Dirichlet eigenvalues satisfy $\lambda_{k,2}\sim E$. We characterize these indices by an integer minimization. For fixed factors the range is $\log k=o(N)$, where $N$ is the number of factors. For boxes of varying shape it can include superexponential indices. The converse for $p<2$ follows by applying heat flow to a signed density and then projecting its signed square root.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\noindent\begin{tabularx}{\linewidth}{@{}p{.28\linewidth}Xp{.13\linewidth}@{}}
\toprule
Setting&Conclusion&Proof\\\midrule
All products&Cheeger equality is characterized by the largest energy share.&\hyperref[geom]{\S\ref*{geom}}\\
Linear spectrum&An integer minimization decides the full initial range.&\hyperref[count]{\S\ref*{count}}\\
Nonlinear spectrum&The same indices work for every fixed exponent. The converse uses a continuous odd map.&\hyperref[trial]{\S\S\ref*{trial}--\ref*{rigid}}\\
Dominant factors&Even the first eigenvalue misses the predicted scale for $p\ne2$.&\hyperref[dom]{\S\ref*{dom}}\\
\bottomrule
\end{tabularx}

\section{Products at different scales}
Let $\Omega_j\subset\R^{d_j}$ range over a fixed finite family of bounded connected Lipschitz domains. Give each a density $w_j$ smooth and strictly positive near the closure. Use the product of $N$ factors $r_i\Omega_{a_i}$, with arbitrary $r_i>0$ and weights $w_{a_i}(x_i/r_i)$. Constant factors in these weights have no effect. Write $D$ for the product and $\mu$ for its measure. Type and scale can change with $N$. Put
\[
 b_j=\lambda_{1,2}(\Omega_j,w_j),\quad
 e_i=b_{a_i}/r_i^2,\quad E=\sum_i e_i,\quad \rho=\max_i e_i/E .
\]
Thus $E$ is the first eigenvalue of the weighted Dirichlet Laplacian on $D$. For $1<p<\infty$ we use the variational sequence
\[
 \lambda_{k,p}=\inf_{\gamma(A)\ge k}\ \sup_{u\in A}\int_D|\nabla u|^p\,d\mu ,
\]
where $A$ ranges over compact symmetric subsets of the unit $L^p(\mu)$ sphere in $W^{1,p}_0(D)$. The genus $\gamma$ is the least dimension of a Euclidean space into which there is a continuous odd map missing zero. The sphere of a $k$-dimensional subspace has genus $k$ by Borsuk--Ulam. Orthogonal projection onto the first $k-1$ eigenfunctions gives the ordinary spectrum with multiplicity at $p=2$.
Write $h$ for the infimum of $\Per_\mu(F)/\mu(F)$ over positive-measure sets of finite perimeter in $D$. Perimeter integrates the density over the reduced boundary in the ambient space, including the exterior boundary.

A subdivision into $m_i$ parts in each of the $d_{a_i}$ directions of factor $i$ suggests the cost
\[
 C(k)=\min\left\{\sum_i e_i(m_i^2-1):\quad
 m_i\in\mathbb N,\ m_i\ge1,\ \prod_i m_i^{d_{a_i}}\ge k\right\}.
\]
For an interval $e_i(m_i^2-1)$ is the increase of the ground energy on each piece. For general factors it is enough to put cubes inside the domain.

\begin{theorem}\label{main}
As $N\to\infty$, $h/(2\sqrt E)\to1$ if and only if $\rho\to0$. For any sequence of positive integers $k$,
\[
 \lambda_{k,2}/E\to1 \quad\Longleftrightarrow\quad C(k)=o(E).
\]
If $\rho\to0$, either condition is equivalent, for each fixed $1<p<\infty$, to
\begin{equation}\label{band}
 \max_{1\le l\le k}\left|\frac{p\,\lambda_{l,p}^{1/p}}{2\sqrt E}-1\right|\longrightarrow0 .
\end{equation}
It suffices then to test $l=k$. For $p\ne2$, \eqref{band} itself forces $\rho\to0$.
\end{theorem}

Briani, Buttazzo and Prinari~\cite[Theorem~2.6]{BBP} obtained the limiting optimal Cheeger ratio over domains in growing dimension. For a fixed finite family, the positive assertion for $\log k=o(N)$ is \cite[Theorem~21.1]{Ercan}. For changing boxes \cite[Theorem~21.5]{Ercan} gives the Cheeger estimate with relative error $O(\rho^{1/3})$ and the spectral conclusion for $(1+\log k)\rho\to0$. Our question is which indices work, allowing arbitrary changes of scale. The lower estimate uses the normalized divergence field of \cite[Lemma~21.2]{Ercan} in the max-flow interpretation of the Cheeger bound~\cite{Grieser}. For the converse, near equality in that argument controls the variation of a density relative to a smooth ground state. This replaces a derivative estimate on $|u|^{p/2}$, which can fail near the nodal set for $p<2$.

\begin{corollary}\label{examples}
For a fixed family without rescaling, \eqref{band} holds precisely for $\log k=o(N)$. For $\rho\to0$, it suffices that the $\ell=\lceil\log_2 k\rceil\le N$ least energies have sum $o(E)$. In particular every subexponential index works.
\end{corollary}
\begin{proof}
Double the subdivisions of the $\ell$ cheapest factors. Their summed energy is at most $\ell E/N$. Conversely for a fixed family, $\sum_i d_{a_i}\log m_i\le C\sum_i e_i(m_i^2-1)$ and $E=O(N)$.
\end{proof}
For boxes $\prod_i(-R_i,R_i)$ one has $e_i=\pi^2/(4R_i^2)$. Take $M=\lfloor\sqrt N\rfloor$ energies equal to one and $N-M$ equal to $N^{-4}$. Subdividing just the latter into $N$ pieces each gives
\[
 k=N^{N-M},\qquad C(k)/E\le (N-M)(N^2-1)N^{-4}/E=O(N^{-3/2}).
\]
Thus even the number of digits of an admissible index can grow faster than $N$.

\section{The Cheeger constant and a smooth approximation}\label{geom}
Let $\psi_j$ denote the positive normalized ground state on $\Omega_j$. Under $\psi_j^2w_j\,dx$ the variable $Y_j=|\nabla\log\psi_j|^2/b_j$ has mean one. It is nonconstant. Indeed the ground state is continuous up to the Lipschitz boundary with zero boundary values by boundary regularity, and has an interior maximum. The gradient vanishes there. Coarea on the squared product ground state and its zero extension gives, with independent copies,
\begin{equation}\label{coarea}
 h/(2\sqrt E)\le \E\sqrt{\sum_i(e_i/E)Y_{a_i}}\le1 .
\end{equation}
If one share is at least $\epsilon>0$, conditional Jensen bounds the middle quantity by $\E\sqrt{1-\epsilon+\epsilon Y_j}<1$ for its type. Indeed the expectation decreases with the share by concavity. This gap is uniform over the finite family.

\begin{lemma}\label{smooth}
For each type extend the weight positively and smoothly to a flat torus containing the closed domain in one chart. There are smooth positive functions $\phi_j$ on the tori and numbers $b'_j\in[(1-\eta)b_j,b_j]$, for every $0<\eta<1/2$, such that
\[
 -w_j^{-1}\diver(w_j\nabla\phi_j)=b'_j\phi_j \quad\text{on }\Omega_j .
\]
For the probability density $\phi_j^2w_j$ on the whole torus, the nonnegative weighted Laplacian has eigenvalues $0=\nu_{j,0}<\nu_{j,1}\le\cdots$ satisfying $\nu_{j,n}\ge c n^{2/d_j}$ for $n\ge1$ with $c>0$ independent of $\eta$.
\end{lemma}
\begin{proof}
Take a smooth nonnegative potential vanishing on the closure and positive outside, for instance a rapidly converging sum of bumps on a countable cover of the complement. Add a positive multiple of this potential to the weighted Laplacian. As the multiplier tends to infinity each fixed eigenvalue increases to the corresponding Dirichlet value. For the upper bound extend the Dirichlet test space by zero. For the lower bound take a fixed finite initial orthonormal family on the torus. Bounded energies give a subsequence converging weakly in $H^1$ and strongly in $L^2$. Each limit vanishes outside the closure by the potential bound, hence belongs to $H^1_0$ by the Lipschitz trace theorem. The limit span gives the lower bound by min--max and lower semicontinuity on each combination.

Take the normalized positive first eigenfunction $\phi_j$ and its eigenvalue $b'_j$ at a sufficiently large multiplier. Conjugation by $\phi_j$ subtracts $b'_j$ from the spectrum, by integration by parts. The first gap stays bounded below since the limiting first eigenvalue is simple. For large $n$, comparison with the unperturbed weighted torus gives the stated estimate by comparison with constant weights and counting lattice points. Only finitely many types occur.
\end{proof}

Dilate the tori with their factors. Let $\Phi$ be the product of their dilated ground states, normalized so that $\pi=\Phi^2\mu$ on the product torus is a probability, extending the notation $\mu$. Put
\[
 v=-\nabla\log\Phi,\qquad A=\sum_i b'_{a_i}/r_i^2 .
\]
On $D$ we have $\diver_\mu v=A+|v|^2$, and the block structure gives $\|Dv\|\le C_\eta \rho E$ in operator norm on the torus. For $\tau>0$ write
\[
 t=\sqrt{|v|^2/E+\tau},\qquad W=v/(\sqrt E\,t),\qquad
 B=A/E-\tau-C_\eta\rho .
\]
Direct differentiation gives
\begin{equation}\label{field}
 \frac{\diver_\mu W}{\sqrt E}
 =\frac{A+|v|^2}{Et}-\frac{\langle Dv\,v,v\rangle}{E^2t^3}
 \ \ge\ t+B/t .
\end{equation}
Since $|W|\le1$, weighted Gauss--Green gives $h\ge 2\sqrt{BE}$ when $B>0$. Take first $\rho\to0$, then $\tau,\eta\to0$, and apply \eqref{coarea}. For intervals one retains the quantitative estimate by taking $v_i=k_i\tan(k_i x_i)$ with $k_i=(1-\eta)\sqrt{e_i}$. The derivative bound there is $\rho E\csc^2(\pi\eta/2)$ and $A=(1-\eta)^2E$. Letting $\tau\downarrow0$ and choosing $\eta=\rho^{1/3}$ gives the stated error.

\section{Counting small sums}\label{count}
A sum of independent factor spectra has eigenvalues indexed by $n_i\ge0$, where $n_i=0$ denotes the ground state. Suppose the individual increments satisfy
\[
 q_i(0)=0,\qquad q_i(n)\ge c e_i n^{2/d_{a_i}}\quad(n\ge1).
\]
This applies both to Lemma~\ref{smooth} and to the shifted Dirichlet spectra, the latter by taking the limit there. Conversely the Dirichlet increment at index $m^{d_j}-1$ in type $j$ is at most $C e_i(m^2-1)$. For $m\ge2$ subdivide a fixed interior cube and use one bump in each cell. Consequently $\lambda_{k,2}-E\le C C(k)$ by tensor products.

\begin{lemma}\label{rank}
If at least $k$ tuples have total increment $o(E)$ uniformly, then $C(k)=o(E)$. The constants require only the stated lower bound.
\end{lemma}
\begin{proof}
Bound the increments of those tuples by $\delta E$ where $\delta>0$ tends to zero. Set $s=N/(E\sqrt\delta)$ and $u_i=s e_i$. The heat trace bound is
\[
 k\le e^{N\sqrt\delta}\prod_i Z_i,\qquad
 Z_i=1+\sum_{n\ge1} e^{-c u_i n^{2/d_{a_i}}}.
\]
Integral comparison gives $Z_i\le 1+C u_i^{-d_{a_i}/2}$. Put $L=\delta^{-1/4}$. On $u_i\le L$ take $m_i=\lceil Z_i^{1/d_{a_i}}\rceil$, and elsewhere take one. The first set costs at most $C N(1+L)/s=o(E)$ since $u_i m_i^2\le C(1+L)$. On the second set each $\log Z_i=o(1)$ uniformly. The remaining logarithmic deficit for $k$ is at most $o(N)$. Double the $m_i$ of the cheapest $\lceil(\log k-\sum_i d_{a_i}\log m_i)_+/\log 2\rceil$ factors in the weights $e_i m_i^2$. Their sum is $o(E)$ by comparison with the mean. The resulting product reaches $k$.
\end{proof}
This proves the linear assertion even when a few factors carry most of the energy.

\section{Disjoint tests}\label{trial}
Assume $\rho\to0$. Applying coarea to $|u|^p$ and then H\"older gives $\lambda_{l,p}^{1/p}\ge h/p$ for every $l$. Suppose $C(k)=o(E)$ and choose minimizing integers. On an unchanged factor use a smooth nonnegative normalized compactly supported function $\psi$ of Dirichlet energy at most $(1+\xi)b_j$ before dilation. We can arrange that $\nabla\log\psi$ has all finite moments under $\psi^2w_j$. Indeed approximate the nonnegative ground state by nonnegative smooth functions of compact support, enclose the support in a smooth interior set and add a small positive bump flat as $\exp(-1/d^2)$ near its boundary, where $d$ is a smooth defining function. All positive powers then have zero trace. On each changed factor take a fixed such bump on each of the $m_i^{d_{a_i}}$ subcubes of an interior cube, scaled and normalized. These choices have disjoint supports.

For each choice of one function per factor take $u=(\prod_i\psi_i)^{2/p}$ after dilation and normalization. These unit functions have disjoint supports across distinct choices. At independent points of laws $\psi_i^2\,d\mu_i$ set $Z_i=|\nabla\log\psi_i|^2$. Then
\[
 \int|\nabla u|^p\,d\mu=(2/p)^p\,\E\Big(\sum_i Z_i\Big)^{p/2}.
\]
All moments of $Z_i/(e_i m_i^2)$ are uniformly bounded for fixed $\xi$ by change of variables and the two-sided bounds on the weights. The changed factors have $\sum_{m_i>1}e_i m_i^2\le4 C(k)/3$, so their normalized sum tends to zero in every fixed $L^r$, $r\ge1$. The unchanged factors have normalized mean at most $1+\xi$ and variance $O_\xi(\rho)$ after summation and division by $E$. Interpolation with the higher moment bounds gives convergence of the centered sum to zero in every fixed $L^r$. Thus the upper limit in \eqref{band} follows on letting $\xi\downarrow0$. Indeed a linear combination has Rayleigh quotient a weighted average of those of its disjoint summands. Use the sphere of any $k$-dimensional subspace of their span.

\section{From near equality to a dimension bound}\label{rigid}
Suppose $\rho\to0$ and the upper bound at $k$ in \eqref{band} holds. Take compact symmetric sets of genus at least $k$ with
\[
 \int |\nabla u|^p\,d\mu\le(1+o(1))(2\sqrt E/p)^p
 \quad\text{uniformly for their members }u .
\]
In Lemma~\ref{smooth} let $\eta\downarrow0$ slowly enough that $C_\eta\rho\to0$, including also the Hessian bounds of the logarithms of the extended weights in $C_\eta$. Choose $\tau\downarrow0$. Thus $B\to1$ in \eqref{field}. The choice of approximation is common to all members of the set.

\begin{lemma}\label{variation}
The signed probability density in absolute value,
\[
 f=\sgn(u)|u|^p/\Phi^2,\qquad \int |f|\,d\pi=1 ,
\]
extended by zero, satisfies $\int|\nabla f|\,d\pi=o(\sqrt E)$ uniformly.
\end{lemma}
\begin{proof}
Write $Q=|u|^p\mu$ and $Z=-p\nabla u/(u\sqrt E)$ off the zero set. Integration by parts in \eqref{field} gives
\[
 2\sqrt B\le \E_Q(t+B/t)\le \E_Q\langle Z,W\rangle
 \le \E_Q |Z|\le(\E_Q|Z|^p)^{1/p}\le2+o(1).
\]
The first deficit is $\E_Q (t-\sqrt B)^2/t=o(1)$. Since $\E_Qt$ stays bounded, $t\to1$ in $L^1(Q)$. Also $|Z|\to2$ in $L^1(Q)$ by strict convexity. Indeed the gap above the tangent of $x^p$ at 2 tends to zero in expectation and controls the absolute deviation away from any neighbourhood of 2. Finally
\[
 \E_Q|Z-|Z|W|\le
 (2\E_Q|Z|)^{1/2}(\E_Q(|Z|-\langle Z,W\rangle))^{1/2}=o(1).
\]
Thus $\E_Q|Z-2tW|=o(1)$. This is the claimed variation divided by $\sqrt E$, since $2tW=2v/\sqrt E$. The Sobolev chain rule applies to $\sgn(u)|u|^p$ by truncation, including at zero.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\begin{scope}[shift={(0.3,0)}]
\draw[->] (-.35,0)--(5.5,0) node[below] {$W$ direction};
\draw[->] (0,-.25)--(0,3.35);
\draw[Teal,very thick,->] (0,0)--(3.6,0) node[below] {$2tW$};
\draw[Ink,very thick,->] (0,0)--(4.45,2.4) node[above] {$Z$};
\draw[dashed,Amber,thick] (4.45,2.4)--(4.45,0);
\draw[Blue,thick,->] (3.6,0)--(4.45,2.4);
\draw[thin,Ink!65] (5.056,0) arc(0:35:5.056);
\node[Ink] at (2.25,3.15) {$\int |Z-2tW|\,dQ=o(1)$};
\node[below] at (2.65,-.62) {variation of $\sgn(u)|u|^p/\Phi^2$};
\end{scope}
\begin{scope}[shift={(8,0)}]
\fill[Teal!12] (0,0) rectangle (2,2.8);
\draw[->] (0,0)--(5.45,0) node[right] {$s$};
\draw[->] (0,0)--(0,3.25);
\draw[thick,Amber] (2,0)--(2,2.8);
\draw[very thick,Blue,domain=0:5.1,samples=65] plot (\x,{2.8*(1-exp(-\x/2))});
\draw[dashed] (0,1.77) node[left] {$1-e^{-1}$}--(5.15,1.77);
\node[below] at (2,0) {$\delta E$};
\node at (1,2.3) {retain};
\node[above] at (3.15,2.75) {$1-\exp(-s/(\delta E))$};
\node[below] at (2.45,-.62) {spectral mass above $\delta E$ is $o(1)$};
\end{scope}
\end{tikzpicture}
\caption{The angular and radial deficits control the variation on the left. On the right, each eigenvalue $s$ beyond the cutoff incurs a fixed heat loss. For a slowly decreasing $\delta$, the total loss of the signed square root tends to zero. Its projection on the shaded range cannot vanish.}\label{fig:project}
\end{figure}

Let $P_s$ be the symmetric heat semigroup for $\pi$ on the product torus, with Dirichlet form $\int|\nabla g|^2\,d\pi$. The Hessian of the negative log density is bounded below by $-K I$, with $K=o(E)$ by the block bounds. We recall the semigroup estimate used in the proof of Buser's inequality~\cite{Ledoux}. For $Ks\le1$,
\begin{equation}\label{heat}
 \int\!\!\int |f(x)-f(y)|\,P_s(x,dy)\,d\pi(x)
 \le C\sqrt s\int|\nabla f|\,d\pi .
\end{equation}
Indeed, writing $L$ for the generator, differentiation gives
$(\partial_s-L)|\nabla P_s g|^2\le2K|\nabla P_sg|^2$ by the Hessian bound. Hence
\[
 2s e^{-2Ks}|\nabla P_sg|^2
 \le 2\int_0^s P_{s-r}|\nabla P_r g|^2\,dr
 =P_s(g^2)-(P_s g)^2 .
\]
Integrate $\int\nabla f\cdot\nabla P_r g\,d\pi$ from 0 to $s$ and take the supremum over $|g|\le1$. This gives the $L^1$ estimate for $f-P_sf$. For indicators the left side in \eqref{heat} equals that norm. Smooth approximation of finite-perimeter sets and integration over level sets give \eqref{heat} by coarea.

Choose $\delta\downarrow0$ so slowly that $s=1/(\delta E)$ satisfies $Ks\le1$ and the right side of \eqref{heat} tends uniformly to zero. Put $G=\sgn(f)\sqrt{|f|}$. Then $\|G\|_{L^2(\pi)}=1$, and
\[
 \langle G,(I-P_s)G\rangle
 =\tfrac12\iint (G(x)-G(y))^2\,P_s(x,dy)\,d\pi(x)
 \le \iint |f(x)-f(y)|\,P_s(x,dy)\,d\pi(x)=o(1).
\]
Thus the projection onto eigenvalues at most $\delta E$ is nonzero by Figure~\ref{fig:project}. Composing with $u\mapsto G$ gives a continuous odd map, since $u\mapsto f$ is continuous from $L^p(\mu)$ to $L^1(\pi)$ and the signed square root is H\"older into $L^2$. The dimension of this spectral space is at least $k$. The torus operator is a sum of factor operators and Lemma~\ref{smooth} gives a uniform lower bound on their increments after scaling. Lemma~\ref{rank} implies $C(k)=o(E)$.

\section{A factor carrying a positive share}\label{dom}
Pass to a subsequence on which one energy share is at least $\epsilon>0$ and its type $j$ is fixed. For $1<p<2$ take the product ground state raised to the power $2/p$. This function belongs to $W^{1,p}_0$ by approximation and H\"older. Its normalized energy is $\E(\sum_i (e_i/E)Y_{a_i})^{p/2}$. As in \eqref{coarea} the upper bound $\E(1-\epsilon+\epsilon Y_j)^{p/2}$ is strictly less than one.

For $p>2$, suppose the first normalized energy tends to one. Choose nonnegative near minimizers $u$ and set $g=u^{p/2}$. By H\"older and the chain rule $g\in H^1_0$, $\int g^2\,d\mu=1$, and
\[
 1\le\int|\nabla g|^2/E\,d\mu
 \le\left(\int\left(\frac{|\nabla g|}{g\sqrt E}\right)^p g^2\,d\mu\right)^{2/p}\to1 .
\]
Strict convexity as in Lemma~\ref{variation} applied to the squared ratio gives $\|\,|\nabla g|/\sqrt E-g\,\|_2\to0$. In the distinguished factor let $P$ be projection onto its normalized first eigenfunction, acting fibrewise. The excess of its own Dirichlet energy above $e_i$ is $o(E)$ because the excesses sum to $o(E)$ and are nonnegative. Its gap is at least $c e_i$. Consequently
\[
 \|g-Pg\|_2=o(1),\qquad
 \|\nabla_i(g-Pg)\|_2^2=o(E).
\]
The second assertion follows by adding $e_i\|g-Pg\|_2^2$ to the factor excess. Therefore $\|(|\nabla_i Pg|/\sqrt E-Pg)_+\|_2=o(1)$. Yet its square is at least
\[
 \|Pg\|_2^2\,\E(\sqrt{\epsilon Y_j}-1)_+^2 .
\]
The expectation is positive. A bounded logarithmic gradient would bound the log ground state along a finite segment from an interior point to a nearest boundary point, contradicting its zero boundary value. This completes Theorem~\ref{main}.

\begin{question}
For the unit cube in dimension $N$ and $k=\lceil e^{\alpha N}\rceil$ with $\alpha>0$, what is the limit of $\lambda_{k,p}^{1/p}/\sqrt N$ for $p\ne2$?
\end{question}

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}